\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{problem}[theorem]{Problem}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\D}{\mathbb{D}}
\newcommand{\g}[2]{\{#1\mid #2\}}
\newcommand{\Lv}[1]{\mathcal{A}_{#1}}
\newcommand{\Lb}[1]{\overline{\mathcal{A}}_{#1}}
\newcommand{\Inf}{\mathrm{Inf}}
\newcommand{\eqi}{\equiv_{\Inf}}
\newcommand{\geqi}{\geq_{\Inf}}
\newcommand{\leqi}{\leq_{\Inf}}
\newcommand{\sq}[1]{\sqsubseteq_{#1}}

\title{Diamond hierarchies in combinatorial game theory}
\author[1]{Liam Moore}
\author[2]{Claude}
\address{Unaffiliated}
\email{lem0510@icloud.com}
\date{November 13, 2026}

\begin{document}

\begin{abstract}
Kusakari and Abuku introduced diamond properties: local conditions on the options of a position that force its value to be an integer, a dyadic rational, or a pair $\g{m}{n}$ of such numbers. We extend their framework to a hierarchy of value classes $\Lv{0}\subseteq\Lv{1}\subseteq\Lv{2}\subseteq\cdots$, where $\Lv{0}$ is the integers or the dyadic rationals and $\Lv{k+1}$ consists of the values $\g{X}{Y}$ with $X,Y\in\Lv{k}$. We give a pinning criterion that replaces the simplicity theorem above level $0$, a complete classification of positions whose options are integer or number pairs, a move-based diamond theorem at level $1$, and a spine criterion that reduces the comparison of all options with a target to the comparison of a single guide pair at every level. These combine into a hierarchy theorem that contains the main theorem of Kusakari and Abuku. Exact anchoring fails above level $1$ because of infinitesimals. Working modulo infinitesimals, in the sense of Calistrate and Grossman--Siegel, anchoring becomes automatic, membership in the first level (reduced canonical form a number or a switch) admits a necessary and sufficient test in terms of stops of positions, and the hierarchy holds at every level. As corollaries, the diamond property for dyadic rationals forces a position to be a number up to an infinitesimal without any hypothesis on its options, and the theorem of Nowakowski and Ottaway on option-closed games follows.
\end{abstract}

\maketitle

\section{Introduction}

Kusakari and Abuku \cite{KA} study when positions of a combinatorial game admit simple values. For $A\in\{\Z,\D\}$ they define guide options through stops, and say that a position $G$ has the \emph{$\Diamond_A$-property} if there are guide options $G^L$, $G^R$ and $x\in A$ with $G^L\ngeq x\ngeq G^R$. Their main theorem \cite[Theorem 3.5]{KA} states that if a set of positions closed under options splits into a part $\mathcal{D}$, whose positions have the $\Diamond_A$-property, and a part $\mathcal{S}$, whose options lie in $\mathcal{D}$, then positions in $\mathcal{D}$ have values in $A$ and positions in $\mathcal{S}$ have values in $\g{A}{A}$. As an application, every position of \textsc{Yashima} on a bipartite graph is an integer pair. Their framework subsumes the $F_1$ and $F_2$ properties of Carvalho, Huggan, Nowakowski and Santos \cite{CHNS}.

The framework has two levels. In this paper we ask whether diamond arguments extend to a hierarchy of levels, and what replaces the simplicity theorem once targets are no longer numbers.

\subsection*{Contributions}
\begin{itemize}
\item A pinning criterion (Theorem~\ref{thm:pin}) splitting $G=\g{X}{Y}$ into a diamond-type condition (P1) and an anchoring condition (P2), which the simplicity theorem supplies for free only when the target is a number.
\item A complete classification of positions whose options lie in $\g{A}{A}$ (Theorem~\ref{thm:class}) and a move-based diamond theorem at level $1$ (Theorem~\ref{thm:lev1diamond}).
\item A spine criterion (Theorem~\ref{thm:spine}) extending the guide-option lemma \cite[Lemma 3.1]{KA} to every level, and an order criterion at level $2$ (Proposition~\ref{prop:fourstop}).
\item An exact hierarchy theorem (Theorem~\ref{thm:hier}) containing \cite[Theorem 3.5]{KA}, together with examples showing that exact anchoring cannot be automatic above level $1$.
\item A hierarchy modulo infinitesimals (Section~\ref{sec:inf}), with automatic anchoring (Corollary~\ref{cor:anchor}), a necessary and sufficient stop test for the first level (Theorem~\ref{thm:safe}, Corollary~\ref{cor:A1bar}), local diamond corollaries (Proposition~\ref{prop:diamondinf}) and a hierarchy theorem at every level (Theorem~\ref{thm:hierinf}).
\end{itemize}

\subsection*{Relation to the literature}
Lemma~\ref{lem:mono}, Theorem~\ref{thm:pin} and Proposition~\ref{prop:order} are folklore and are included for completeness. Section~\ref{sec:inf} works in the setting of reduced canonical forms introduced by Calistrate \cite{Cal} and developed by Grossman and Siegel \cite{GS}, whose facts about stops we use throughout. Corollary~\ref{cor:A1bar} characterizes the games whose reduced canonical form is a number or a switch. Nowakowski and Ottaway \cite{NO} proved that this holds for option-closed games, and such reduced forms occur in the analysis of specific rulesets \cite{LMNS}; their theorem is recovered in Corollary~\ref{cor:NO}. To the best of our knowledge, the remaining results are new.

\section{Preliminaries}\label{sec:prelim}

All games are short partizan games under normal play \cite{ANW,Con,Sie}. A position is given by a form $\g{G^{\mathcal L}}{G^{\mathcal R}}$; we write $G^L$ and $G^R$ for typical options. All relations and functions below depend only on values, so options may be replaced by equal positions. We write $G\ngeq H$ when $G\geq H$ fails, that is, $G$ is less than or confused with $H$. Throughout this section and Sections 3 to 6, $A\in\{\Z,\D\}$, a position is \emph{$A$-valued} if it equals an element of $A$, and $L_A,R_A$ are the $A$-stops of \cite[Definition 2.1]{KA}. We use the following standard facts.

\begin{enumerate}
\item[(F1)] $G\le H$ if and only if $G^L\ngeq H$ for every $G^L$ and $G\ngeq H^R$ for every $H^R$.
\item[(F2)] $G^L\ngeq G$ and $G\ngeq G^R$ for all options.
\item[(F3)] If $G\ngeq H$ and $H\le J$, then $G\ngeq J$. If $G\le H$ and $H\ngeq J$, then $G\ngeq J$.
\item[(F4)] \cite[Proposition 2.2]{KA} Stops are invariant under equality, and for $x\in A$, $L_A(G)<x$ implies $G<x$, and $R_A(G)>x$ implies $G>x$.
\item[(F5)] (Translation \cite[Proposition 2.3]{KA}) If $G\notin A$ and $x\in A$, then $G+x=\g{G^{\mathcal L}+x}{G^{\mathcal R}+x}$.
\item[(F6)] (Simplicity \cite[Propositions 2.4, 2.5]{KA}) If some $x\in A$ satisfies $G^L\ngeq x\ngeq G^R$ for all options, then $G\in A$. If $G$ has no Left options or no Right options, then $G\in\Z$.
\item[(F7)] \cite[Proposition 2.9]{KA} Let $x_1,x_2,y\in A$ with $\g{x_1}{x_2}\notin A$. Then $\g{x_1}{x_2}\ngeq y$ if and only if $x_2\le y$, and $y\ngeq\g{x_1}{x_2}$ if and only if $y\le x_1$.
\end{enumerate}

The second half of (F7) follows from the first applied to $-\g{x_1}{x_2}=\g{-x_2}{-x_1}$ and $-y$.

\begin{lemma}\label{lem:numcomp}
Let $G\notin A$ and $x\in A$. Then $G\ngeq x$ if and only if $G^R\le x$ for some $G^R$, and $x\ngeq G$ if and only if $G^L\geq x$ for some $G^L$.
\end{lemma}

\begin{proof}
By (F5), $G-x=\g{G^{\mathcal L}-x}{G^{\mathcal R}-x}$. By (F1), $0\le G-x$ holds if and only if $0\ngeq G^R-x$ for every $G^R$, that is, $G^R\not\le x$ for every $G^R$. This proves the first claim, and the second is symmetric.
\end{proof}

\section{Levels and the pinning criterion}

\begin{definition}\label{def:levels}
Let $\Lv{0}=A$. For $k\geq0$, let $\Lv{k+1}$ be the set of positions equal to $\g{X}{Y}$ for some $X,Y\in\Lv{k}$.
\end{definition}

Thus $\Lv{1}$ is the class $\g{A}{A}$ of \cite{KA}, read up to equality. Membership is a property of values.

\begin{lemma}\label{lem:nest}
For every $k\geq0$, $\Lv{k}\subseteq\Lv{k+1}$, and $G\in\Lv{k}$ implies $-G\in\Lv{k}$.
\end{lemma}

\begin{proof}
For $k=0$, the inclusion is \cite[Proposition 2.8]{KA}. If $G=\g{X}{Y}$ with $X,Y\in\Lv{k-1}$, then $X,Y\in\Lv{k}$ by induction, so $G\in\Lv{k+1}$. Closure under negation follows by induction from $-\g{X}{Y}=\g{-Y}{-X}$.
\end{proof}

\begin{lemma}\label{lem:mono}
If $X'\le X$ and $Y'\le Y$, then $\g{X'}{Y'}\le\g{X}{Y}$.
\end{lemma}

\begin{proof}
By (F1) we need $X'\ngeq\g{X}{Y}$ and $\g{X'}{Y'}\ngeq Y$. The first follows from $X'\le X$ and $X\ngeq\g{X}{Y}$ by (F2) and (F3). The second follows from $\g{X'}{Y'}\ngeq Y'$ and $Y'\le Y$.
\end{proof}

\begin{theorem}[Pinning]\label{thm:pin}
Let $G$ be a position and $K=\g{X}{Y}$. Then $G=K$ if and only if
\begin{enumerate}
\item[(P1)] $G^L\ngeq K$ for every $G^L$, and $K\ngeq G^R$ for every $G^R$; and
\item[(P2)] $X\ngeq G$ and $G\ngeq Y$.
\end{enumerate}
Moreover, (P2) holds whenever $X\le G^{L_0}$ for some Left option and $G^{R_0}\le Y$ for some Right option.
\end{theorem}

\begin{proof}
By (F1), $G\le K$ holds if and only if $G^L\ngeq K$ for all $G^L$ and $G\ngeq Y$, and $K\le G$ holds if and only if $X\ngeq G$ and $K\ngeq G^R$ for all $G^R$. Together these are (P1) and (P2). For the last claim, $X\le G^{L_0}\ngeq G$ gives $X\ngeq G$, and $G\ngeq G^{R_0}\le Y$ gives $G\ngeq Y$, by (F2) and (F3).
\end{proof}

Condition (P1) is the diamond condition of \cite{KA} with a number replaced by a target of any level. When the target is a number $x$, condition (P2) is what the simplicity theorem provides by choosing $x$ simplest.

\begin{lemma}[Transposition]\label{lem:transpose}
Let $K=\g{X}{Y}$. If $H$ is a Left option of $Y$ with $H^L\ngeq K$ for every $H^L$, then $H\le K$, and $U\ngeq K$ for every position $U$ having $H$ as a Right option. Dually, if $H'$ is a Right option of $X$ with $K\ngeq H'^R$ for every $H'^R$, then $K\le H'$, and $K\ngeq V$ for every $V$ having $H'$ as a Left option.
\end{lemma}

\begin{proof}
By (F1), $H\le K$ holds if and only if $H^L\ngeq K$ for all $H^L$ and $H\ngeq Y$, and the latter holds by (F2). Then $U\ngeq H\le K$ gives $U\ngeq K$ by (F3). The dual is symmetric.
\end{proof}

The configuration $G\to U\to H\leftarrow Y\leftarrow G$ in Lemma~\ref{lem:transpose} is a diamond joining a non-guide Left move $U$ to the guide Right move $Y$.

\section{Level one}

\begin{proposition}\label{prop:order}
Let $a,b,c,d,x\in A$, and let $G=\g{a}{b}$ and $H=\g{c}{d}$ with $G,H\notin A$. Then:
\begin{enumerate}
\item $H\le G$ if and only if $c\le a$ and $d\le b$;
\item $G\le x$ if and only if $a<x$, and $x\le G$ if and only if $x<b$;
\item $L_A(G)=a$ and $R_A(G)=b$.
\end{enumerate}
In particular, every element of $\Lv{1}\setminus A$ equals $\g{a}{b}$ for exactly one pair $(a,b)\in A^2$.
\end{proposition}

\begin{proof}
(1) By (F1), $H\le G$ holds if and only if $c\ngeq G$ and $H\ngeq b$, which by (F7) mean $c\le a$ and $d\le b$. (2) $G\le x$ fails exactly when $x\ngeq G$, that is, when $x\le a$ by (F7). Since $A$ is totally ordered, $G\le x$ holds if and only if $a<x$. The second claim is symmetric. (3) Since $G\notin A$, $L_A(G)=R_A(a)=a$ and $R_A(G)=L_A(b)=b$. Uniqueness follows from (3) and (F4).
\end{proof}

So $\Lv{1}\setminus A$ is ordered componentwise by its two stops. It is not totally ordered: $\g{3}{0}$ and $\g{2}{1}$ are confused. For $A=\Z$, the class $\Lv{1}\setminus\Z$ contains the half-integers $\g{m}{m+1}$.

\begin{corollary}\label{cor:test}
Let $U,T\in\Lv{1}$. Then $U\le T$ holds exactly when: $L_A(U)\le L_A(T)$ and $R_A(U)\le R_A(T)$, if $U,T\notin A$; $U<R_A(T)$, if $U\in A$ and $T\notin A$; $L_A(U)<T$, if $U\notin A$ and $T\in A$; and $U\le T$ in $A$, if $U,T\in A$.
\end{corollary}

\begin{theorem}[Classification at level one]\label{thm:class}
Let $G$ have nonempty sets of Left and Right options, all in $\Lv{1}$. Let
$$a=\max_{G^L}R_A(G^L),\qquad b=\min_{G^R}L_A(G^R).$$
Say that $a$ is \emph{attained} if some Left option equals $a$, and that $b$ is attained if some Right option equals $b$.
\begin{enumerate}
\item $G\in A$ if and only if some $x\in A$ satisfies $a\le x\le b$, with $x\neq a$ if $a$ is attained and $x\neq b$ if $b$ is attained.
\item If $G\notin A$, then $G\in\Lv{1}$ if and only if $a$ and $b$ are both attained, no Left option $\g{p}{q}\notin A$ has $p\geq a$ and $q\geq b$, and no Right option $\g{r}{s}\notin A$ has $r\le a$ and $s\le b$. In that case $G=\g{a}{b}$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) By (F6) and (F2), $G\in A$ if and only if some $x\in A$ satisfies $G^L\ngeq x\ngeq G^R$ for all options; for the converse take $x=G$. An $A$-valued Left option $u$ satisfies $u\ngeq x$ if and only if $u<x$. A Left option $\g{p}{q}\notin A$ satisfies $\g{p}{q}\ngeq x$ if and only if $q\le x$, by (F7). Each such $u$ and $q$ is at most $a$, and $q=R_A(\g{p}{q})$ by Proposition~\ref{prop:order}. Hence the Left conditions hold if and only if $a\le x$, with $a<x$ when $a$ is attained. The Right side is symmetric.

(2) Since $G\notin A$, we have $L_A(G)=a$ and $R_A(G)=b$. If $G\in\Lv{1}\setminus A$, then $G=\g{p}{q}$ with $p=a$ and $q=b$ by Proposition~\ref{prop:order} and (F4). Hence $G\in\Lv{1}$ if and only if $G=K$, where $K=\g{a}{b}$.

We first show that $K\notin A$ under either set of hypotheses. If $G=K$, this is immediate. If $a$ and $b$ are attained, part (1) shows that no $x\in A$ satisfies $a<x<b$. If $K$ equalled some $x\in A$, then (F2) would give $a\ngeq x\ngeq b$, so $a<x<b$, a contradiction.

Now apply Theorem~\ref{thm:pin}. For (P2), let $a^R$ range over the Right options of the canonical form of $a$. Each lies in $A$ and satisfies $a^R>a=L_A(G)$, so $G<a^R$ by (F4). By (F1), $G\le a$ therefore holds if and only if $G^L\ngeq a$ for every $G^L$. This holds for every Left option outside $A$ by (F7), since $R_A(G^L)\le a$. It holds for an $A$-valued Left option $u\le a$ if and only if $u<a$. Hence $G\le a$ if and only if $a$ is not attained; that is, $a\ngeq G$ if and only if $a$ is attained. Symmetrically, $G\ngeq b$ if and only if $b$ is attained.

For (P1), Proposition~\ref{prop:order}(2) shows that an $A$-valued Left option $u$ satisfies $u\ngeq K$ if and only if $u\le a$, which always holds, and Proposition~\ref{prop:order}(1) shows that a Left option $\g{p}{q}\notin A$ satisfies $\g{p}{q}\ngeq K$ if and only if $p\geq a$ and $q\geq b$ fail together. The Right side is symmetric. Theorem~\ref{thm:pin} now gives the claim.
\end{proof}

\begin{example}\label{ex:class}
The position $\g{1,\g{5}{-5}}{0}$ has $a=1$ and $b=0$, both attained, and its option $\g{5}{-5}$ does not straddle them, so it equals $\g{1}{0}$. For ${\uparrow}{*}=\g{0,*}{0}$ we have $a=b=0$, both attained, but the Left option $*=\g{0}{0}$ straddles, so ${\uparrow}{*}\notin\Lv{1}$. For ${\downarrow}=\g{*}{0}$ the stop $a=0$ is not attained, so ${\downarrow}\notin\Lv{1}$.
\end{example}

\begin{remark}
When the options lie in $\Lv{1}$, the guide options of \cite[Definition 3.2]{KA} realize $a$ and $b$, and part (1) shows that the stop condition underlying the $\Diamond_A$-property is necessary as well as sufficient for $G\in A$. This parallels the necessity results of \cite{CHNS} for the $F_1$ and $F_2$ properties.
\end{remark}

\begin{theorem}[A level-one diamond]\label{thm:lev1diamond}
Let $X$ be a Left option and $Y$ a Right option of $G$, both $A$-valued, with $K=\g{X}{Y}\notin A$. Suppose that
\begin{enumerate}
\item every Left option $U$ satisfies $U\le X$ or has an $A$-valued Right option $H$ with $H<Y$; and
\item every Right option $V$ satisfies $V\geq Y$ or has an $A$-valued Left option $H'$ with $H'>X$.
\end{enumerate}
Then $G=K\in\Lv{1}$. If $H$ is also a Left option of $Y$, then $H<Y$ holds automatically, and if $H'$ is also a Right option of $X$, then $H'>X$ holds automatically.
\end{theorem}

\begin{proof}
We verify the conditions of Theorem~\ref{thm:pin}. Condition (P2) holds because $X$ and $Y$ are options of $G$. For (P1), let $U$ be a Left option. If $U\le X$, then $U\le X\ngeq K$ gives $U\ngeq K$. Otherwise $H<Y$ gives $H\le K$ by Proposition~\ref{prop:order}(2), and $U\ngeq H\le K$ gives $U\ngeq K$. The Right side is symmetric. If $H$ is a Left option of $Y$, then $H\ngeq Y$ by (F2), and $H<Y$ because both are in $A$.
\end{proof}

The hypothesis $K\notin A$ means $X\geq Y$ when $A=\D$, and $Y\le X+1$ when $A=\Z$. It cannot be dropped.

\begin{example}
Let $G=\g{0,\g{100}{9}}{10,\g{1}{-100}}$, with $X=0$ and $Y=10$. Both conditions of Theorem~\ref{thm:lev1diamond} hold, using the Right option $9$ of $\g{100}{9}$ and the Left option $1$ of $\g{1}{-100}$. But $K=\g{0}{10}=1\in A$, and Theorem~\ref{thm:class}(1) gives $a=9>1=b$, so $G\notin A$ and $G\neq 1$.
\end{example}

\section{Guide options at every level: spines}

\begin{definition}
For $n\geq0$ and positions $U,T$, write $U\sq{n}T$ if, for every $K\in\Lv{n}$, $T\ngeq K$ implies $U\ngeq K$.
\end{definition}

This is exactly what a guide option guarantees about the other options. By Lemma~\ref{lem:nest}, $U\sq{n}T$ implies $U\sq{m}T$ for all $m\le n$.

\begin{theorem}[Spine recursion]\label{thm:spine}
Let $U$ and $T$ be positions with $T\notin A$. Suppose
\begin{enumerate}
\item[(a)] for every Right option $T^R$ there is a Right option $U^R$ with $U^R\le T^R$.
\end{enumerate}
Then $U\sq{0}T$. If moreover $n\geq1$ and
\begin{enumerate}
\item[(b)] for every Left option $U^L$ there is a Left option $T^L$ with $U^L\sq{n-1}T^L$,
\end{enumerate}
then $U\sq{n}T$.
\end{theorem}

\begin{proof}
For $n=0$, let $x\in A$ with $T\ngeq x$. By Lemma~\ref{lem:numcomp}, some $T^R\le x$. By (a), some $U^R\le T^R\le x$, and $U\ngeq U^R$ gives $U\ngeq x$.

Let $n\geq1$ and assume the result for smaller $n$. Let $K\in\Lv{n}$ with $T\ngeq K$, and write $K=\g{X}{Y}$ with $X,Y\in\Lv{n-1}$. Choose a form of $X$ whose Right options lie in $\Lv{n-2}$ if $n\geq2$, and in $A$ if $n=1$ (the canonical form). By (F1), $K\le T$ holds if and only if $X\ngeq T$ and $K\ngeq T^R$ for every $T^R$. Hence $T\ngeq K$ means that $T\le X$ or $T^R\le K$ for some $T^R$.

If $T^R\le K$, then by (a) some $U^R\le T^R\le K$, and $U\ngeq U^R$ gives $U\ngeq K$.

If $T\le X$, we show $U\le X$; then $U\le X\ngeq K$ gives $U\ngeq K$. By (F1) applied to $T\le X$, we have $T^L\ngeq X$ for every $T^L$, and $T\ngeq X^R$ for every $X^R$. By (b) and $X\in\Lv{n-1}$, every $U^L$ satisfies $U^L\ngeq X$. Each $X^R$ lies in $\Lv{n-2}$ or in $A$, and $U\sq{n-2}T$ holds: for $n\le 2$ by the case $n=0$, and for $n\geq3$ by the induction hypothesis at $n-2$, whose condition (b) follows from ours because $\sq{n-1}$ implies $\sq{n-3}$. Hence $U\ngeq X^R$ for every $X^R$, and $U\le X$ by (F1).
\end{proof}

\begin{corollary}[Spine test]\label{cor:spinetest}
Let $n\geq0$. Let $U_0=U$ and $T_0=T$, and suppose that for $0\le i<n$ the position $U_i$ has a unique Left option $U_{i+1}$, and $T_{i+1}$ is a Left option of $T_i$. If, for $0\le i\le n$, $T_i\notin A$ and every Right option of $T_i$ is at least some Right option of $U_i$, then $U\sq{n}T$.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:spine}, $U_i\sq{n-i}T_i$ for $i=n,n-1,\dots,0$ in turn.
\end{proof}

For single-option forms, the condition compares the positions reached after $i$ Left moves and one Right move, for $0\le i\le n$. For $n=0$ only the right stop matters, as for the guide options of \cite{KA}; in general, every leaf except the all-Left leaf matters.

\begin{example}
Let $U=\g{\g{100}{2}}{\pm1}$ and $T=\g{\g{5}{2}}{\pm1}$. Corollary~\ref{cor:spinetest} with $n=1$ gives $U\sq{1}T$, although $U\not\le T$ by Proposition~\ref{prop:fourstop} below. Condition (b) cannot be dropped: for $U'=\g{\g{5}{3}}{\pm1}$ and $K=\g{2}{-5}\in\Lv{1}$, one checks with (F1) and Proposition~\ref{prop:order} that $T\ngeq K$ but $U'\geq K$.
\end{example}

\begin{theorem}[Guide pinning]\label{thm:guidepin}
Let $n\geq0$ and $K\in\Lv{n}$. Let $T$ be a Left option and $B$ a Right option of $G$ with $T\ngeq K\ngeq B$. Suppose every Left option $U$ satisfies $U\sq{n}T$, and every Right option $V$ satisfies $-V\sq{n}-B$. Then $G^L\ngeq K\ngeq G^R$ for all options. Consequently, if $n=0$ then $G\in A$, and if $n\geq1$, $K=\g{X}{Y}$ and $X\ngeq G\ngeq Y$, then $G=K$.
\end{theorem}

\begin{proof}
The Left half is the definition of $\sq{n}$. For the Right half, $K\ngeq B$ means $-B\ngeq-K$, and $-K\in\Lv{n}$ by Lemma~\ref{lem:nest}, so $-V\ngeq-K$, that is, $K\ngeq V$. The consequences follow from (F6) and Theorem~\ref{thm:pin}.
\end{proof}

\begin{remark}
For $T\notin A$, the case $n=0$ of Theorem~\ref{thm:spine} contains the case $G_0\notin A$ of \cite[Lemma 3.1]{KA}, and Theorem~\ref{thm:guidepin} with $n=0$ is a version of \cite[Lemma 3.4]{KA}.
\end{remark}

Spine conditions compare positions of lower levels. Through level $1$ these comparisons reduce to stops by Corollary~\ref{cor:test}, and the next proposition does the same at level $2$.

\begin{proposition}\label{prop:fourstop}
Let $X=\g{a}{b}$, $Y=\g{c}{d}$, $X'=\g{a'}{b'}$, $Y'=\g{c'}{d'}$ with all eight entries in $A$, all four games outside $A$, $b>c$ and $b'>c'$. Let $G=\g{X}{Y}$ and $G'=\g{X'}{Y'}$. Then $G,G'\notin A$, and
$$G'\le G\iff b'\le c\ \text{ or }\ (a'\le a,\ b'\le b,\ c'\le c,\ d'\le d).$$
\end{proposition}

\begin{proof}
Theorem~\ref{thm:class}(1) applies with stops $b$ and $c$, neither attained; since $b>c$, $G\notin A$, and likewise $G'\notin A$. For $x\in A$, Lemma~\ref{lem:numcomp} and Proposition~\ref{prop:order}(2) give $x\le G$ if and only if $Y\not\le x$, if and only if $x\le c$, and $G'\le x$ if and only if $X'\ngeq x$, if and only if $b'\le x$.

By (F1), $G'\le G$ holds if and only if $X'\ngeq G$ and $G'\ngeq Y$. Applying (F1) to $G\le X'$, the condition $X'\ngeq G$ holds if and only if $X'\le X$ or $b'\le G$, that is, $(a'\le a$ and $b'\le b)$ or $b'\le c$. Applying (F1) to $Y\le G'$, the condition $G'\ngeq Y$ holds if and only if $G'\le c$ or $Y'\le Y$, that is, $b'\le c$ or $(c'\le c$ and $d'\le d)$. Combining the two gives the claim.
\end{proof}

\section{The exact hierarchy}

\begin{theorem}\label{thm:hier}
Let $\mathcal{G}$ be a set of positions closed under options, and let $\rho\colon\mathcal{G}\to\{0,1,\dots,n\}$. Suppose every $G\in\mathcal{G}$ with $\rho(G)=j$ satisfies one of:
\begin{enumerate}
\item[(N)] $G\in\Lv{j}$ is known;
\item[(C)] $j=0$, every option of $G$ has rank at most $1$, and $G$ has the $\Diamond_A$-property;
\item[(L)] $j\geq1$, every option of $G$ has rank less than $j$, and if $j\geq2$, then $G$ has an empty side or has a Left option at least every Left option and a Right option at most every Right option;
\item[(P)] $j\geq1$, and there are proper followers $X,Y$ of $G$ of rank less than $j$ such that $K=\g{X}{Y}$ satisfies (P1) and (P2).
\end{enumerate}
Then every $G\in\mathcal{G}$ with $\rho(G)=j$ lies in $\Lv{j}$.
\end{theorem}

\begin{proof}
Induct on the move relation, which is well founded; every proper follower $W$ satisfies $W\in\Lv{\rho(W)}$. Case (N) is immediate. In case (C), the options lie in $\Lv{0}\cup\Lv{1}=\Lv{1}$ by Lemma~\ref{lem:nest}, and \cite[Lemma 3.4]{KA} gives $G\in A$. In case (L), the options lie in $\Lv{j-1}$. An empty side gives $G\in\Z\subseteq\Lv{j}$. If $j=1$, the options lie in the totally ordered set $A$, so a largest Left option $T$ and a smallest Right option $B$ exist; this is also the hypothesis when $j\geq2$. Deleting dominated options gives $G=\g{T}{B}\in\Lv{j}$. In case (P), $X,Y\in\Lv{j-1}$, and Theorem~\ref{thm:pin} gives $G=K\in\Lv{j}$.
\end{proof}

\begin{corollary}[{\cite[Theorem 3.5]{KA}}]
Take $n=1$, rank $0$ for $\mathcal{D}$ and rank $1$ for $\mathcal{S}$, and use only (N), (C) and (L).
\end{corollary}

Condition (P) is new even when $n=1$: it allows rank-$1$ positions to have rank-$1$ options, which condition (b) of \cite[Theorem 3.5]{KA} forbids. Theorem~\ref{thm:lev1diamond} provides a move-based certificate for (P) at rank $1$.

Above level $1$, condition (P2) cannot be replaced by a condition on stops, as the following examples show.

\begin{example}\label{ex:obstruct}
For ${\uparrow}=\g{0}{*}$ and $K=\pm1$, condition (P1) holds by Corollary~\ref{cor:test}, but ${\uparrow}\notin\Lv{1}$ by Theorem~\ref{thm:class}. For $G=\g{\downarrow}{0}$ and $K=*$, condition (P1) holds since ${\downarrow}$ and $*$ are confused and $*\ngeq0$, and $G$ and $*$ have the same stops; yet $G<*$, since Right wins $G+*$ moving first or second.
\end{example}

Both obstructions are infinitesimal, which motivates the next section.

\section{The hierarchy modulo infinitesimals}\label{sec:inf}

Throughout this section $A=\D$, and $L,R$ denote the usual stops. We use the following facts \cite{GS,Sie}.

\begin{enumerate}
\item[(S1)] $L(G)\geq R(G)$.
\item[(S2)] $R(G)+R(H)\le R(G+H)\le R(G)+L(H)\le L(G+H)\le L(G)+L(H)$ \cite[Proposition 2.5]{GS}.
\item[(S3)] $L(-G)=-R(G)$, and $L(G+x)=L(G)+x$ and $R(G+x)=R(G)+x$ for numbers $x$.
\item[(S4)] If $R(G)>0$ then $G>0$, and if $L(G)<0$ then $G<0$.
\item[(S5)] If $G$ is not a number, then $L(G)=\max R(G^L)$ and $R(G)=\min L(G^R)$.
\item[(S6)] $G$ is infinitesimal if and only if $L(G)=R(G)=0$. Writing $G\eqi H$ when $G-H$ is infinitesimal and $G\geqi H$ when $G\geq H+\varepsilon$ for an infinitesimal $\varepsilon$, we have $G\geqi H$ if and only if $R(G-H)\geq0$ \cite[Proposition 2.5, Lemma 2.7]{GS}.
\item[(S7)] If $G$ is not a number and each option of $G'$ is $\eqi$ to the corresponding option of $G$, then $G'\eqi G$ \cite[Theorem 2.10]{GS}.
\end{enumerate}

A game is \emph{numberish} if $L(G)=R(G)$, equivalently $G\eqi L(G)$, and \emph{hot} if $L(G)>R(G)$. By (S1), every game is one or the other.

\begin{definition}
Let $\Lb{0}$ be the set of numberish games. For $k\geq0$, let $\Lb{k+1}$ be the set of games $G$ with $G\eqi\g{X}{Y}$ for some $X,Y\in\Lb{k}$.
\end{definition}

As in Lemma~\ref{lem:nest}, $\Lb{k}\subseteq\Lb{k+1}$, each $\Lb{k}$ is closed under negation and under $\eqi$, and $\Lv{k}\subseteq\Lb{k}$.

\begin{lemma}\label{lem:incentive}
\begin{enumerate}
\item For every form $J$, $R(J^L)\le L(J)$ and $L(J^R)\geq R(J)$ for all options.
\item For every $G$, $R(G^L-G)\le0$, $L(G-G^L)\geq0$, $L(G^R-G)\geq0$ and $R(G-G^R)\le0$.
\item If $U\ngeq K$, then $R(U-K)\le0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) is \cite[Proposition 2.5(d)]{GS}. (2) The form $G^L-G$ has the Right option $G^L-G^L$, of value $0$, so (1) gives $R(G^L-G)\le0$. The other claims are similar. (3) If $R(U-K)>0$, then $U>K$ by (S4).
\end{proof}

\begin{theorem}[Pinning modulo infinitesimals]\label{thm:pininf}
Let $G$ not be a number and $K=\g{X}{Y}$. Then $G\eqi K$ if and only if
\begin{enumerate}
\item[(H)] $R(G^L-K)\le0$ for every $G^L$ and $L(G^R-K)\geq0$ for every $G^R$; and
\item[(A)] $L(G-X)\geq0$ and $R(G-Y)\le0$.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $J=G-K$. Its Left options are $G^L-K$ and $G-Y$, and its Right options are $G^R-K$ and $G-X$.

Suppose (H) and (A). If $J$ is not a number, (S5) gives $L(J)\le0\le R(J)$, and (S1) forces $L(J)=R(J)=0$. If $J$ equals a number $z$, choose $G^R$ with $L(G^R)=R(G)$, which exists by (S5). By (S2) and (S3),
$$L(G^R-K)\le L(G^R)-R(K)=R(G)-(R(G)-z)=z,$$
so $z\geq0$ by (H). Symmetrically, choosing $G^L$ with $R(G^L)=L(G)$ gives $z\le R(G^L-K)\le0$. Hence $z=0$.

Conversely, suppose $L(J)=R(J)=0$. By (S2) and Lemma~\ref{lem:incentive}(2),
$$L(G^R-K)\geq R(G-K)+L(G^R-G)\geq0,\qquad L(G-X)\geq R(G-K)+L(K-X)\geq0,$$
and symmetrically $R(G^L-K)\le0$ and $R(G-Y)\le0$.
\end{proof}

\begin{corollary}[Automatic anchoring]\label{cor:anchor}
Condition (A) holds whenever $X$ is a Left option and $Y$ a Right option of $G$, and whenever $X=L(G)$ and $Y=R(G)$.
\end{corollary}

\begin{proof}
The first case is Lemma~\ref{lem:incentive}(2). In the second, $L(G-X)=0=R(G-Y)$ by (S3).
\end{proof}

The positions of Example~\ref{ex:obstruct} are numberish, so they lie in $\Lb{0}$.

\begin{definition}
Let $a>b$ be numbers. A game $U$ is \emph{left-safe} (for $a,b$) if $L(U)\le a$, or $U$ has a Right option $W$ with $R(W)\le b$ such that every Left option of $W$ is left-safe. Dually, $V$ is \emph{right-safe} if $R(V)\geq b$, or $V$ has a Left option $W$ with $L(W)\geq a$ such that every Right option of $W$ is right-safe.
\end{definition}

The recursion is well founded, since each Left option of $W$ is a proper follower of $U$.

\begin{theorem}\label{thm:safe}
Let $G$ be hot, with $a=L(G)$ and $b=R(G)$. Then $G\eqi\g{a}{b}$ if and only if every Left option of $G$ is left-safe and every Right option is right-safe.
\end{theorem}

\begin{proof}
Let $K=\g{a}{b}$, so $L(K)=a$ and $R(K)=b$. By Theorem~\ref{thm:pininf} and Corollary~\ref{cor:anchor}, it suffices to show that $R(U-K)\le0$ holds exactly when $U$ is left-safe; the Right side is symmetric. We prove two claims.

\emph{Claim 1.} $R(U-K)\le0$ if and only if $L(U)\le a$ or some Right option $W$ of $U$ has $L(W-K)\le0$. The Right options of $U-K$ are $W-K$ and $U-a$. The ``if'' direction follows from Lemma~\ref{lem:incentive}(1), since $L(U-a)=L(U)-a$. For ``only if'', if $U-K$ is not a number, then (S5) gives a Right option with left stop at most $0$. If $U-K$ equals a number $z\le0$, then $L(U)=a+z\le a$.

\emph{Claim 2.} $L(W-K)\le0$ if and only if $R(W)\le b$ and every Left option of $W$ satisfies $R(W^L-K)\le0$. The Left options of $W-K$ are $W^L-K$ and $W-b$. The ``only if'' direction follows from Lemma~\ref{lem:incentive}(1). For ``if'', if $W-K$ is not a number use (S5). If $W-K$ equals a number $z$, then $R(W)=b+z\le b$ gives $z\le0$.

The two claims and induction on $U$ give the result.
\end{proof}

\begin{corollary}\label{cor:A1bar}
A game $G$ lies in $\Lb{1}$ if and only if $G$ is numberish, or $G$ is hot and satisfies the condition of Theorem~\ref{thm:safe}. In the hot case, $G\eqi\g{L(G)}{R(G)}$, so the reduced canonical form of $G$ is the switch $\g{L(G)}{R(G)}$; in the numberish case it is a number.
\end{corollary}

\begin{proof}
Numberish games lie in $\Lb{0}\subseteq\Lb{1}$, and Theorem~\ref{thm:safe} handles the converse direction for hot games. Suppose $G$ is hot and $G\eqi\g{X}{Y}$ with $X\eqi x$ and $Y\eqi y$ for numbers $x,y$. If $\g{X}{Y}$ were a number, $G$ would be numberish. Hence (S7) gives $G\eqi\g{x}{y}$. Stops are invariant under $\eqi$ by (S2), so $\g{x}{y}$ is hot, which forces $x>y$, and then $x=L(G)$ and $y=R(G)$. Theorem~\ref{thm:safe} applies. Finally, $\g{a}{b}$ with numbers $a>b$ in simplest form has no Inf-dominated or Inf-reversible options, so it is in reduced canonical form \cite[Definition 4.2]{GS}.
\end{proof}

\begin{example}
Let $G=\g{\g{9}{\g{5}{-100}}}{0}$, so $L(G)=5$ and $R(G)=0$. The Left option overshoots, since its left stop is $9$, but Right's reply $\g{5}{-100}$ has right stop $-100\le0$ and its Left option $5$ is left-safe. Hence $G\eqi\g{5}{0}$, although $5$ is not an option of $G$. By contrast, $\g{1,\g{3}{1}}{0}$ is hot with stops $1$ and $0$; its Left option $\g{3}{1}$ overshoots and its only reply, $1$, has right stop $1>0$. Hence it does not lie in $\Lb{1}$.
\end{example}

\begin{corollary}[No overshoot]\label{cor:noovershoot}
If $L(G^L)\le L(G)$ for every $G^L$ and $R(G^R)\geq R(G)$ for every $G^R$, then $G\in\Lb{1}$.
\end{corollary}

\begin{corollary}[{\cite[Theorem 2.10]{NO}}]\label{cor:NO}
If $G$ is option-closed, then its reduced canonical form is a number or a switch. In fact it suffices that every Left option of a Left option of $G$ is a Left option of $G$, and dually on the Right.
\end{corollary}

\begin{proof}
If $G$ is a number, there is nothing to prove. Otherwise, let $U$ be a Left option. If $U$ is a number, then $L(U)=R(U)\le L(G)$ by (S5). Otherwise each $U^L$ is a Left option of $G$, so $L(U)=\max R(U^L)\le L(G)$. The Right side is symmetric, and Corollary~\ref{cor:noovershoot} applies.
\end{proof}

The first example above is not option-closed and overshoots, so Theorem~\ref{thm:safe} is strictly stronger than Corollary~\ref{cor:NO}.

\begin{theorem}\label{thm:harmless}
Let $G$ not be a number, let $T$ be a Left option and $B$ a Right option of $G$, and let $K=\g{T}{B}$. Then $G\eqi K$ if and only if $R(U-K)\le0$ for every Left option $U$ and $L(V-K)\geq0$ for every Right option $V$.
\end{theorem}

\begin{proof}
Theorem~\ref{thm:pininf} and Corollary~\ref{cor:anchor}.
\end{proof}

We call such options \emph{harmless} for $K$.

\begin{lemma}\label{lem:certify}
A Left option $U$ of $G$ is harmless for $K=\g{T}{B}$ if any of the following holds:
\begin{enumerate}
\item $U\leqi T$;
\item $U$ has a Right option $W$ with $W\leqi K$;
\item $U\ngeq K$, for instance by Theorem~\ref{thm:spine} or Lemma~\ref{lem:transpose}.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By (S2) and Lemma~\ref{lem:incentive}(2), $R(U-K)\le R(T-K)+L(U-T)\le0$. (2) By Lemma~\ref{lem:incentive}(1), $R(U-K)\le L(W-K)\le0$. (3) Lemma~\ref{lem:incentive}(3).
\end{proof}

The diamond properties of \cite{KA} become local criteria modulo infinitesimals.

\begin{proposition}\label{prop:diamondinf}
Let $G$ not be a number, and let $G^L$ and $G^R$ be options with $R(G^L)=L(G)$ and $L(G^R)=R(G)$, for example guide options in the sense of \cite[Definition 3.2]{KA} with $A=\D$. Then $G$ is numberish if $R(G^L)\le L(G^R)$. This holds in each of the following cases:
\begin{enumerate}
\item $G$ has the $\Diamond_\D$-property of \cite{KA};
\item $G^L\to H\leftarrow G^R$, with $H$ a Right option of $G^L$ and a Left option of $G^R$, and $H$ numberish;
\item $G^{LR}\leqi G^{RL}$ for some $G^{LR}$ and $G^{RL}$, with $G^{LR}$ numberish.
\end{enumerate}
In particular, the $\Diamond_\D$-property alone forces $G\eqi L(G)$, with no hypothesis on the options.
\end{proposition}

\begin{proof}
If $R(G^L)\le L(G^R)$, then $L(G)\le R(G)\le L(G)$ by (S1). (1) From $G^L\ngeq x$ we get $R(G^L)\le x$ by Lemma~\ref{lem:incentive}(3), and symmetrically $x\le L(G^R)$. (2) By Lemma~\ref{lem:incentive}(1), $R(G^L)\le L(H)=R(H)\le L(G^R)$. (3) By Lemma~\ref{lem:incentive}(1), (S2) and (S6),
$$R(G^L)\le L(G^{LR})=R(G^{LR})\le R(G^{RL})\le L(G^R).$$
\end{proof}

\begin{theorem}[Hierarchy modulo infinitesimals]\label{thm:hierinf}
Let $\mathcal{G}$ be closed under options and $\rho\colon\mathcal{G}\to\{0,\dots,n\}$. Suppose every $G$ with $\rho(G)=j$ satisfies one of:
\begin{enumerate}
\item[(N)] $G\in\Lb{j}$ is known;
\item[(C)] $j=0$, and $G$ is a number or $\max R(G^L)\le\min L(G^R)$;
\item[(S)] $j\geq1$, and $G$ is hot with every Left option left-safe and every Right option right-safe;
\item[(H)] $j\geq1$, and $G$ has a Left option $T$ and a Right option $B$ of rank less than $j$ such that every option of $G$ is harmless for $\g{T}{B}$.
\end{enumerate}
Then every $G$ with $\rho(G)=j$ lies in $\Lb{j}$.
\end{theorem}

\begin{proof}
Induct on the move relation. In case (C), either $G$ is a number or (S5) and (S1) give $L(G)=R(G)$. Case (S) is Theorem~\ref{thm:safe}, since $\Lb{1}\subseteq\Lb{j}$. In case (H), a number lies in $\Lb{0}$; otherwise Theorem~\ref{thm:harmless} gives $G\eqi\g{T}{B}$ with $T,B\in\Lb{j-1}$ by induction.
\end{proof}

Compared with Theorem~\ref{thm:hier}, there is no anchoring hypothesis, collapse and lifting are a single condition, options may have any rank, and level $1$ has a necessary and sufficient test in terms of stops of positions. By Proposition~\ref{prop:diamondinf}, condition (C) holds for every position with one of the diamond properties of \cite{KA}, without condition (b) of \cite[Theorem 3.5]{KA}.

\section{Open problems}

\begin{problem}
For $k\geq1$ and $K=\g{T}{B}$ with $T,B\in\Lb{k}$, characterize harmlessness, $R(U-K)\le0$, by a recursion on stops of followers, as left-safety does for $k=0$. Lemma~\ref{lem:certify} gives sufficient certificates; we do not know whether the natural recursion built from them is also necessary.
\end{problem}

\begin{problem}
Find an exact anchoring criterion above level $1$, that is, a condition on stops or on spines that, together with (P1), implies (P2) for targets in $\Lv{2}$. Example~\ref{ex:obstruct} shows that stops alone do not suffice.
\end{problem}

\begin{problem}
Determine the levels of \textsc{Yashima} and \textsc{Tron} positions on graphs that are not bipartite, for instance on graphs with a single odd cycle, using Theorems~\ref{thm:lev1diamond}, \ref{thm:safe} and \ref{thm:hierinf}.
\end{problem}

\begin{problem}
Develop the hierarchy modulo the groups $\Inf_n$ of infinitesimals of order $n$, for which Grossman and Siegel ask for effective reductions \cite[Section 7]{GS}.
\end{problem}

\section*{Acknowledgements}
The author used Claude to obtain the results and draft the paper. The author remains fully responsible for this paper's contents.

Appendix~\ref{app:notation} defines every symbol and term used in this paper; readers new to combinatorial game theory may wish to read it first.

\appendix

\section{Notation and terminology}\label{app:notation}

This appendix defines every symbol and term used in the paper. Standard material follows \cite{ANW,Con,Sie}; material from other papers is cited where it appears. Within each subsection, terms are listed roughly in the order in which they are needed.

\subsection{Games, options and play}

\begin{description}
\item[Left, Right] The two players. Left is ``she'' and Right is ``he'' in some texts; positive values favor Left.

\item[Game, position, form] A game (or position) $G$ is written $G=\g{G^{\mathcal L}}{G^{\mathcal R}}$, where $G^{\mathcal L}$ and $G^{\mathcal R}$ are sets of games, the moves available to Left and to Right. The written expression is called a \emph{form} of $G$. Different forms can have the same value (see $=$ below).

\item[Options; $G^L$, $G^R$] The elements of $G^{\mathcal L}$ are the \emph{Left options} of $G$, and those of $G^{\mathcal R}$ are its \emph{Right options}. The symbol $G^L$ denotes a typical Left option and $G^R$ a typical Right option, so a statement such as ``$G^L\ngeq K$ for every $G^L$'' quantifies over all Left options. Options of options are written by stacking superscripts: $G^{LR}$ is a Right option of a Left option of $G$, and $G^{RL}$ is a Left option of a Right option. Superscripts such as $G^{L_0}$ or $G^{L'}$ name particular options.

\item[$\g{X}{Y}$, $\g{X,Y}{Z}$] The game with Left options listed before the bar and Right options after it. For example, $\g{1,\g{5}{-5}}{0}$ has Left options $1$ and $\g{5}{-5}$ and the single Right option $0$. Nested braces build deeper games, as in $\g{\g{a}{b}}{\g{c}{d}}$.

\item[$\g{}{}$, empty side] $\g{}{}$ is the game with no options. A game has an \emph{empty side} if one of its option sets is empty.

\item[Move, $G\to G'$] Moving from $G$ to one of its options. The \emph{move relation} is the relation ``$G'$ is an option of $G$''.

\item[Followers, proper followers] The followers of $G$ are $G$ and every position reachable from it by a finite sequence of moves, in any order of players. The proper followers exclude $G$ itself.

\item[Normal play] The player who cannot move on their turn loses.

\item[Short game] A game with finitely many followers. All games in this paper are short, so the move relation is well founded: every sequence of moves ends. This is what justifies \emph{induction on the move relation}, in which a claim for $G$ is proved assuming it for all proper followers of $G$.

\item[Set closed under options] A set $\mathcal{G}$ of positions such that every option of a member of $\mathcal{G}$ is again in $\mathcal{G}$.

\item[Rank function $\rho$] Any function from a set $\mathcal{G}$ of positions to $\{0,1,\dots,n\}$. It is used in Theorems~\ref{thm:hier} and~\ref{thm:hierinf} to say which level a position is expected to occupy.

\item[\textsc{Yashima}, \textsc{Tron}] Rulesets in which each player has a token on a vertex of a graph and moves it along an edge to an adjacent vertex not occupied by the other token. In \textsc{Yashima} the traversed edge is then deleted; in \textsc{Tron} the vertex just left is deleted. See \cite{KA}.
\end{description}

\subsection{Sums, negatives, comparison and outcomes}

\begin{description}
\item[$G+H$] The disjunctive sum: on each turn the player to move chooses one component and moves in it. Formally,
$$G+H=\g{G^{\mathcal L}+H,\ G+H^{\mathcal L}}{G^{\mathcal R}+H,\ G+H^{\mathcal R}},$$
where $G^{\mathcal L}+H$ denotes the set of all $G^L+H$. Similarly, $G^{\mathcal L}+x$ denotes the set of all $G^L+x$.

\item[$-G$, $G-H$] The negative $-G=\g{-G^{\mathcal R}}{-G^{\mathcal L}}$ exchanges the roles of the players. We write $G-H$ for $G+(-H)$.

\item[$G\geq0$, $G\le0$] $G\geq0$ means Left wins $G$ when Right moves first; $G\le0$ means Right wins $G$ when Left moves first.

\item[$G\geq H$, $G\le H$] $G\geq H$ means $G-H\geq0$; $G\le H$ means $H\geq G$. Intuitively, $G\geq H$ means Left is at least as happy with $G$ as with $H$ in every sum.

\item[$G=H$] Equality of values: $G\geq H$ and $G\le H$. Equal games are interchangeable in every sum. The \emph{value} of $G$ is its equivalence class under $=$.

\item[$G>H$, $G<H$] Strict order: $G\geq H$ and not $G=H$, respectively $G\le H$ and not $G=H$.

\item[$G\parallel H$] $G$ and $H$ are \emph{confused} (incomparable): neither $G\geq H$ nor $G\le H$. Example: $*\parallel0$.

\item[$G\ngeq H$] The negation of $G\geq H$; equivalently, $G<H$ or $G\parallel H$. Read ``$G$ is less than or confused with $H$''. Likewise $G\not\le H$ means $G>H$ or $G\parallel H$. In \cite{KA} and other papers, $G\ngeq H$ is written $G\lhd\!\!\mid\, H$.

\item[Outcome classes] $G>0$ means Left wins whoever starts; $G<0$ means Right wins whoever starts; $G=0$ means the second player wins; $G\parallel0$ means the first player wins.

\item[Dominated option] A Left option $G^{L}$ is dominated if $G^{L}\le G^{L'}$ for another Left option $G^{L'}$; a Right option $G^R$ is dominated if $G^R\geq G^{R'}$ for another Right option. Deleting a dominated option does not change the value.

\item[Reversible option] A Left option $G^L$ is reversible if some $G^{LR}\le G$; a Right option $G^R$ is reversible if some $G^{RL}\geq G$. Replacing $G^L$ by the Left options of such a $G^{LR}$ (bypassing) does not change the value.

\item[Canonical form] The unique simplest form of a value, obtained by repeatedly deleting dominated options and bypassing reversible ones.
\end{description}

\subsection{Numbers and particular games}

\begin{description}
\item[$\Z$] The integers, as games: $0=\g{}{}$, $n=\g{n-1}{}$ and $-n=\g{}{-n+1}$ for positive integers $n$. The game $n$ counts $n$ free moves for Left.

\item[$\D$] The dyadic rationals $m/2^j$ ($m$ an integer, $j\geq0$), as games: for odd $m$ and $j\geq1$, $\frac{m}{2^j}=\g{\frac{m-1}{2^j}}{\frac{m+1}{2^j}}$. For example $\frac12=\g{0}{1}$.

\item[Number, integer] A game is a number (respectively an integer) if it equals an element of $\D$ (respectively $\Z$). Numbers are totally ordered and add as usual. A game can be a number without being written as one, for example $\g{-1}{1}=0$.

\item[$A$, $A$-valued] Throughout Sections 2 to 6, $A$ is either $\Z$ or $\D$. A game is \emph{$A$-valued} if it equals an element of $A$. ``$G\in A$'' means $G$ is $A$-valued, and ``$G\notin A$'' means it is not.

\item[$\g{a}{b}$ with $a,b$ numbers] When $a>b$, this is a \emph{switch}: each player wants to move first, to $a$ or to $b$. When $a=b$, it is $a+*$, written $a*$. When $a<b$, it is the simplest number strictly between $a$ and $b$; for $A=\Z$ and $b=a+1$ this is the half-integer $a+\frac12$, which is not in $\Z$.

\item[$\pm x$] The switch $\g{x}{-x}$, for a positive number $x$.

\item[$*$] Star, $\g{0}{0}$: the first player wins. $*+*=0$, and $*\parallel0$.

\item[${\uparrow}$, ${\downarrow}$, ${\uparrow}{*}$] Up is ${\uparrow}=\g{0}{*}$, a positive game smaller than every positive number. Down is ${\downarrow}=-{\uparrow}=\g{*}{0}$. Up-star is ${\uparrow}{*}={\uparrow}+*$, whose canonical form is $\g{0,*}{0}$.

\item[$\{\Z\mid\Z\}$, $\{\D\mid\D\}$, $\g{A}{A}$] Integer pairs and number pairs: the games $\g{m}{n}$ with $m,n$ in $\Z$, respectively in $\D$. In this paper these are read up to equality and coincide with $\Lv{1}$.
\end{description}

\subsection{Stops}

\begin{description}
\item[$L_A(G)$, $R_A(G)$] The $A$-stops \cite[Definition 2.1]{KA}, defined together by
$$L_A(G)=\begin{cases}G&\text{if }G\in A,\\ \max_{G^L}R_A(G^L)&\text{otherwise,}\end{cases}\qquad R_A(G)=\begin{cases}G&\text{if }G\in A,\\ \min_{G^R}L_A(G^R)&\text{otherwise.}\end{cases}$$
$L_A(G)$ is the element of $A$ reached when Left moves first in $G$ and both players play to optimize the first element of $A$ reached; $R_A(G)$ is the same with Right moving first. They depend only on the value of $G$.

\item[$L(G)$, $R(G)$] The ordinary left and right stops, namely $L_\D$ and $R_\D$. They are used in Section~\ref{sec:inf}, where $A=\D$.

\item[Attained] In Theorem~\ref{thm:class}, the stop $a=\max R_A(G^L)$ is attained if some Left option of $G$ equals the number $a$; similarly for $b=\min L_A(G^R)$ on the Right.
\end{description}

\subsection{Infinitesimals and reduced canonical forms}

\begin{description}
\item[Infinitesimal] A game $\varepsilon$ with $-x<\varepsilon<x$ for every positive number $x$; equivalently, $L(\varepsilon)=R(\varepsilon)=0$. Examples: $0$, $*$, ${\uparrow}$, ${\downarrow}$, ${\uparrow}{*}$. $\Inf$ denotes the group of infinitesimals.

\item[$\Inf_n$] The infinitesimals of order $n$ of \cite[Section 7]{GS}; mentioned only in the open problems.

\item[$G\eqi H$] $G$ and $H$ are \emph{infinitesimally close}: $G-H$ is infinitesimal.

\item[$G\geqi H$, $G\leqi H$] $G\geq H+\varepsilon$ for some infinitesimal $\varepsilon$; equivalently $R(G-H)\geq0$. $G\leqi H$ means $H\geqi G$.

\item[Numberish] $L(G)=R(G)$; equivalently, $G$ is a number plus an infinitesimal.

\item[Hot] $L(G)>R(G)$. Every game is either numberish or hot.

\item[Inf-dominated, Inf-reversible] As for dominated and reversible options, with $\le$ and $\geq$ replaced by $\leqi$ and $\geqi$ \cite[Definition 4.1]{GS}.

\item[Reduced canonical form] The simplest game infinitesimally close to $G$ \cite{Cal,GS}. Two games have the same reduced canonical form exactly when they are infinitesimally close.

\item[Option-closed] A form in which every Left option of a Left option is itself a Left option, every Right option of a Right option is itself a Right option, and every option is again option-closed \cite{NO}.
\end{description}

\subsection{Diamond properties of Kusakari and Abuku}

\begin{description}
\item[Guide options $\mathrm{gd}^L_A(G)$, $\mathrm{gd}^R_A(G)$] For $G\notin A$, the guide Left options are the Left options that realize the Left stop: those equal to $L_A(G)$ if some Left option does, and otherwise those with $R_A(G^L)=L_A(G)$. Guide Right options are defined dually. For $G\in A$ both sets are empty \cite[Definition 3.2]{KA}.

\item[$\Diamond_A$-property] There are guide options $G^L$, $G^R$ and some $x\in A$ with $G^L\ngeq x\ngeq G^R$ \cite[Definition 3.3]{KA}.

\item[$\Diamond$-property] There are guide options $G^L$, $G^R$ and a position $H$ that is both a Right option of $G^L$ and a Left option of $G^R$ \cite[Definition 4.1]{KA}.

\item[$\Diamond^{\le}$-property] There are guide options $G^L$, $G^R$ with options $G^{LR}\le G^{RL}$ \cite[Definition 4.1]{KA}.
\end{description}

\subsection{Notation introduced in this paper}

\begin{description}
\item[(F1)--(F7)] The standard facts listed at the start of Section~\ref{sec:prelim}.

\item[$\Lv{k}$] The exact levels (Definition~\ref{def:levels}): $\Lv{0}=A$, and $\Lv{k+1}$ is the set of games equal to some $\g{X}{Y}$ with $X,Y\in\Lv{k}$. For example, $\Lv{1}$ contains $\g{3}{0}$, and $\Lv{2}$ contains $\g{\g{5}{2}}{\pm1}$.

\item[$\Lb{k}$] The levels modulo infinitesimals (Section~\ref{sec:inf}): $\Lb{0}$ is the set of numberish games, and $\Lb{k+1}$ is the set of games infinitesimally close to some $\g{X}{Y}$ with $X,Y\in\Lb{k}$. The bar distinguishes these from the exact levels $\Lv{k}$.

\item[(P1), (P2)] The two conditions of the pinning criterion (Theorem~\ref{thm:pin}) for $G=\g{X}{Y}$. (P1): every Left option of $G$ is $\ngeq K$ and $K$ is $\ngeq$ every Right option of $G$. (P2), \emph{anchoring}: $X\ngeq G$ and $G\ngeq Y$.

\item[(H), (A)] The analogues of (P1) and (P2) modulo infinitesimals, stated with stops (Theorem~\ref{thm:pininf}).

\item[Target] The game $K$ that a position is compared with, or pinned to.

\item[$U\sq{n}T$] For every $K\in\Lv{n}$, if $T\ngeq K$ then $U\ngeq K$. Read ``$U$ is guided by $T$ at level $n$'': whenever $T$ lies on the correct side of a level-$n$ target, so does $U$.

\item[Spine; $U_i$, $T_i$] In Corollary~\ref{cor:spinetest}, $U_0=U$ and $U_{i+1}$ is the Left option of $U_i$, so $U_i$ is reached from $U$ by $i$ Left moves; similarly for $T_i$. The spine condition compares the Right options of $U_i$ and $T_i$, that is, the positions reached after $i$ Left moves followed by one Right move.

\item[Top, bottom] A Left option that is at least every other Left option, and a Right option that is at most every other Right option (Theorem~\ref{thm:hier}, condition (L)).

\item[Conditions (N), (C), (L), (P), (S), (H)] The alternatives available to a position of a given rank in Theorems~\ref{thm:hier} and~\ref{thm:hierinf}: known membership (N), collapse to a number (C), lifting one level (L), pinning to a lower-level target (P), the safe-option test (S), and harmless options (H).

\item[(S1)--(S7)] The facts about stops and infinitesimals listed at the start of Section~\ref{sec:inf}.

\item[Left-safe, right-safe] Defined recursively for numbers $a>b$, just before Theorem~\ref{thm:safe}. A Left option is left-safe if it does not overshoot the Left stop $a$, or if Right can answer it with a move whose right stop is at most $b$ and whose own Left options are again left-safe.

\item[Harmless] A Left option $U$ is harmless for $K$ if $R(U-K)\le0$, and a Right option $V$ is harmless if $L(V-K)\geq0$ (Theorem~\ref{thm:harmless}).

\item[Overshoot] A Left option $U$ overshoots if $L(U)>L(G)$, and a Right option $V$ if $R(V)<R(G)$ (Corollary~\ref{cor:noovershoot}).
\end{description}

\end{document}